\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\newcommand{\D}{\mathbf{D}}
\newcommand{\C}{\mathbf{C}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\begin{document}
\title{Double negation degrees of bounded BCK-algebras}
\hypersetup{pdftitle={Double negation degrees of bounded BCK-algebras},pdfauthor={Responsible person: Yufeng Liu}}
\author{Responsible person: Yufeng Liu\\
Hokkaido University\\
ORCID 0009-0006-8032-7848\\
\small (Primarily AI-generated text; no human author claimed)}
\date{Version 3, 28 December 2026}
\maketitle
\begin{abstract}
Evans studied the satisfiability degree of equations in finite BCK-algebras: the probability that a randomly chosen element satisfies the equation. For the double negation equation $\neg\neg x=x$ in bounded BCK-algebras it was proved there that the degree of an algebra of order $n$ is one of the numbers $k/n$ with $2\le k\le n$, and conjectured that each of these values is reached by some algebra of order $n$. This is Conjecture~4.8 of \cite{ev}. We prove the conjecture. The proof is one small explicit algebra, given by a short formula. Hence every rational number in $(0,1]$ is the double negation degree of a finite bounded BCK-algebra. The result is formalized in Lean~4.
\end{abstract}

\section{Introduction}
A BCK-algebra is a set $A$ with a binary operation $\cdot$ and a constant $0$ that obeys the five axioms listed in Section~\ref{sec:proof}. It carries a natural order: $x\le y$ means $x\cdot y=0$. If the algebra has a largest element $1$, it is called \emph{bounded}, and the term $\neg x=1\cdot x$ behaves like a negation. In general $\neg\neg x\le x$, and the two need not be equal. Evans \cite{ev} defines the \emph{double negation degree} of a bounded BCK-algebra $A$ of order $n$ as the proportion of the elements $x$ with $\neg\neg x=x$. This is the degree of satisfiability of the equation $\neg\neg x=x$. The degree of an algebra of order $n$ is one of the values $2/n,3/n,\dots,(n-1)/n,1$, and the extreme values $2/n$ and $(n-1)/n$ are reached by some algebra for every $n\ge3$ \cite[Theorems~4.5 and~4.6]{ev}. The conjecture is about the values in between.

\begin{theorem}[{Conjecture~4.8 of \cite{ev}, extended to $n\ge2$}]\label{thm:main}
For every $n\ge2$ and every $k$ with $2\le k\le n$ there is a bounded BCK-algebra of order $n$ whose double negation degree is $k/n$. Consequently, every rational number in $(0,1]$ is the double negation degree of a finite bounded BCK-algebra.
\end{theorem}

The conjecture in \cite{ev} is stated for $n\ge3$. Our algebra also covers $n=2$: for $n=k=2$ it is the two-element algebra, whose degree is $1$. Evans reports that this was observed for the orders $3$, $4$, and $5$ \cite{ev}. For the \emph{commuting degree}, the proportion of pairs that commute, the analogous conjecture was made in the same paper and proved later in \cite{ev2}; the double negation case is not treated there. The conjecture is stated without proof, as a \texttt{Prop}, in the Lean formalization of \cite{ev} by Google DeepMind \cite{fp}. We found no earlier proof.

One remark on the upper bound. In \cite{ev} the bound $(n-1)/n$ is stated for every non-commutative algebra. As noted in \cite{fp} (example \texttt{InvolutiveNonCommFour}), it needs the assumption that $\neg\neg x=x$ fails for some $x$: on the chain $0<a<b<1$ put $1\cdot a=b$, $1\cdot b=a$, $b\cdot a=b$, $x\cdot0=x$, and $x\cdot y=0$ for $x\le y$; this is a bounded non-commutative BCK-algebra of degree $1$. This does not affect the conjecture, since the values $k/n$ with $2\le k\le n$ are the same.

The two extreme values were already known in \cite{ev} for every $n\ge3$: Is\'{e}ki's extension of any BCK-algebra of order $n-1$ has degree $2/n$ \cite[Theorem~4.5]{ev}, and for $n\ge4$ the one-element extension $\D_{n-1}$ of the chain $\C_{n-1}$ has order $n$ and degree $(n-1)/n$ \cite[Theorem~4.6]{ev}; for $n=3$ a separate algebra is used there. Theorem~\ref{thm:main} gives all the values in between. For $k=n$ our algebra is the chain $\C_n$, which is commutative. The second part of Theorem~\ref{thm:main} follows: if $q\in\mathbb Q$ with $0<q\le1$, write $q=q_{\mathrm n}/q_{\mathrm d}$ in lowest terms and apply the first part with $n=2q_{\mathrm d}$ and $k=2q_{\mathrm n}$.

\section{The algebra}\label{sec:proof}
We use the axioms of \cite{ev}. A \emph{BCK-algebra} is an algebra $(A;\cdot,0)$ such that, for all $x,y,z\in A$,
\begin{enumerate}
\item[(BCK1)] $\bigl[(x\cdot y)\cdot(x\cdot z)\bigr]\cdot(z\cdot y)=0$,
\item[(BCK2)] $\bigl[x\cdot(x\cdot y)\bigr]\cdot y=0$,
\item[(BCK3)] $x\cdot x=0$,
\item[(BCK4)] $0\cdot x=0$,
\item[(BCK5)] $x\cdot y=0$ and $y\cdot x=0$ imply $x=y$.
\end{enumerate}
It is \emph{bounded} if it has a largest element $1$, that is, $x\cdot1=0$ for all $x$. The order of $A$ is its number of elements. We write $\neg x=1\cdot x$.

Let $2\le k\le n$ and put $r=n-k$. We define a bounded BCK-algebra $A_{n,k}$ on the set $\{0,1,\dots,n-1\}$ with $0$ as the zero and the element $n-1$ as the one. In products such as $1\cdot x$, the constant $1$ always means this element. The elements $0,\dots,r$ form a flat part, and $r+1,\dots,n-1$ form a chain above them. The operation is $x\cdot y=s_r(x,y)$ with
\[
s_r(x,y)=
\begin{cases}
0 & \text{if } x,y\le r \text{ and } y=x,\\
x & \text{if } x,y\le r \text{ and } y\ne x,\\
0 & \text{if } x\le r \text{ and } y>r,\\
x & \text{if } x>r \text{ and } y\le r,\\
r+(x-y) & \text{if } x>r,\ y>r,\ y<x,\\
0 & \text{if } x>r,\ y>r,\ y\ge x.
\end{cases}
\]
Within the flat part, $x\cdot y$ is $0$ on the diagonal and $x$ elsewhere; from the flat part to the chain the result is $0$; from the chain to the flat part it is $x$; and on the chain the operation is $x\cdot y=r+(x-y)$, cut off at $0$. In every case $s_r(x,y)\le x$ as a natural number.

\begin{theorem}\label{thm:alg}
The algebra $A_{n,k}$ is a bounded BCK-algebra of order $n$.
\end{theorem}

\begin{proof}
The order is $n$. We check the axioms. We say that an element is \emph{flat} if it is at most $r$, and \emph{tall} otherwise. In the proofs we use the six lines of the formula for $s_r$; we refer to them as (a)--(f) in this order.

We start with three facts that hold for all $x$:
\begin{enumerate}
\item[(i)] $x\cdot x=0$: lines (a) and (f).
\item[(ii)] $0\cdot x=0$: $0$ is flat, so lines (a) and (c).
\item[(iii)] $x\cdot0=x$: line (b) if $x$ is flat and $x\ne0$, line (a) if $x=0$, line (d) if $x$ is tall.
\end{enumerate}
We also use the following consequence of line (f):
\begin{enumerate}
\item[(iv)] if $x$ is tall and $x\le y$, then $x\cdot y=0$, because $y$ is then tall too.
\end{enumerate}

(BCK4) is fact (ii), and (BCK3) is fact (i).

(BCK5) Assume $x\cdot y=y\cdot x=0$. If $x=0$, then $y\cdot x=y\cdot0=y$ by (iii), so $y=0$. If $x$ is flat and $x\ne0$, then $x\cdot y=0$ means that $y=x$ or $y$ is tall; but if $y$ is tall, then $y\cdot x=y\ne0$ by line (d). So $y=x$. If $x$ is tall, then $x\cdot y=0$ forces $y$ tall and $x\le y$, and $y\cdot x=0$ forces $y\le x$; so $x=y$.

(BCK2) We show $\bigl[x\cdot(x\cdot y)\bigr]\cdot y=0$ in four cases.
\begin{enumerate}
\item $x,y$ flat. If $x=y$, then $x\cdot y=0$, $x\cdot0=x$ by (iii), and $x\cdot y=0$. If $x\ne y$, then $x\cdot y=x$, $x\cdot x=0$ by (i), and $0\cdot y=0$ by (ii).
\item $x$ flat, $y$ tall. Then $x\cdot y=0$ by line (c), $x\cdot0=x$ by (iii), and $x\cdot y=0$ again.
\item $x$ tall, $y$ flat. Then $x\cdot y=x$ by line (d), $x\cdot x=0$ by (i), and $0\cdot y=0$ by (ii).
\item $x,y$ tall. If $x\le y$, then $x\cdot y=0$, $x\cdot0=x$ by (iii), and $x\cdot y=0$ again. If $y<x$, put $z=x\cdot y=r+(x-y)$ by line (e). Then $z$ is tall and $z<x$, and line (e) again gives $x\cdot z=r+(x-z)=y$. So the expression is $y\cdot y=0$ by (i).
\end{enumerate}

(BCK1) We show $\bigl[(x\cdot y)\cdot(x\cdot z)\bigr]\cdot(z\cdot y)=0$. Put $u=x\cdot y$ and $v=x\cdot z$. We go through the eight cases given by whether $x$, $y$, $z$ are flat or tall.

First, $x$ flat. Then $u\in\{0,x\}$ if $y$ is flat and $u=0$ if $y$ is tall; likewise for $v$, with $z$ in place of $y$; and $u,v\le r$.
\begin{enumerate}
\item $x,y,z$ flat. If $x=y$, then $u=0$ and the expression is $0\cdot(z\cdot y)=0$ by (ii). If $x\ne y$ and $x\ne z$, then $u=v=x$, so $u\cdot v=0$ by (i). If $x\ne y$ and $x=z$, then $v=0$, $u\cdot v=u\cdot0=u=x$ by (iii), and $z\cdot y=x\cdot y=x$, so the expression is $x\cdot x=0$.
\item $x,y$ flat, $z$ tall. Then $v=0$, so $u\cdot v=u\cdot0=u$ by (iii), and $z\cdot y=z$ by line (d). Since $u\le r<z$, line (c) gives $u\cdot z=0$.
\item $x$ flat, $y$ tall, $z$ flat. Then $u=0$ and the expression is $0\cdot(z\cdot y)=0$ by (ii).
\item $x$ flat, $y,z$ tall. Then $u=v=0$, so the expression is $0\cdot(z\cdot y)=0$ by (ii).
\end{enumerate}
Now $x$ tall. If $y$ is flat, then $u=x$ by line (d); if $y$ is tall, then $u=0$ or $u=r+(x-y)$, which is tall and at most $x$. Likewise for $v$ and $z$.
\begin{enumerate}\setcounter{enumi}{4}
\item $x$ tall, $y,z$ flat. Then $u=v=x$, so $u\cdot v=0$ by (i), and the expression is $0\cdot(z\cdot y)=0$ by (ii).
\item $x$ tall, $y$ tall, $z$ flat. Then $v=x$ and $z\cdot y=0$ by line (c). If $x\le y$, then $u=0$, so $u\cdot v=0\cdot x=0$ by (ii), and the expression is $0\cdot0=0$. If $y<x$, then $u=r+(x-y)$, which is tall and at most $x$; so $u\cdot v=u\cdot x=0$, and the expression is $0\cdot0=0$.
\item $x,z$ tall, $y$ flat. Then $u=x$ and $z\cdot y=z$ by line (d). If $x\le z$, then $v=0$, so $u\cdot v=x\cdot0=x$ by (iii), and $x\cdot z=0$ by line (f). If $x>z$, then $v=r+(x-z)$ by line (e), which is tall, and $v<x$ because $z>r$. So $u\cdot v=r+(x-v)=z$ by line (e), and the expression is $z\cdot z=0$ by (i).
\item $x,y,z$ tall. If $x\le y$, then $u=0$ and the expression is $0\cdot(z\cdot y)=0$ by (ii). So assume $y<x$, and $u=r+(x-y)$ by line (e), which is tall. If $x\le z$, then $x>y$ gives $z>y$, so $z\cdot y=r+(z-y)$ by line (e), which is tall. Also $v=0$, so $u\cdot v=u\cdot0=u$ by (iii). Since $u=r+(x-y)\le r+(z-y)=z\cdot y$ and $u$ is tall, fact (iv) gives $u\cdot\bigl(z\cdot y\bigr)=0$. If $x>z$, then $v=r+(x-z)$ by line (e). If $z\le y$, then $z\cdot y=0$ and $u\le v$, so $u\cdot v=0$, and the expression is $0\cdot0=0$. If $y<z$, then $u\cdot v=r+(u-v)=r+(z-y)$ by line (e), and $z\cdot y=r+(z-y)$, so the expression is $\bigl(z\cdot y\bigr)\cdot\bigl(z\cdot y\bigr)=0$ by (i).
\end{enumerate}

Finally, $x\cdot1=x\cdot(n-1)=0$ for all $x$: line (c) if $x$ is flat, and line (f) if $x$ is tall, since $x\le n-1$.
\end{proof}

\begin{corollary}\label{cor:count}
The double negation degree of $A_{n,k}$ is $k/n$. The elements $x$ with $\neg\neg x=x$ are exactly $0$ and $r+1,\dots,n-1$.
\end{corollary}

\begin{proof}
Let $x$ be an element. If $x$ is flat, then $\neg x=1\cdot x=1$ by line (d), since $1$ is tall, and $\neg\neg x=1\cdot1=0$ by line (f). This equals $x$ only for $x=0$.

Let $x$ be tall. If $x<n-1$, then $\neg x=r+(n-1-x)$ by line (e). This is tall and less than $n-1$, so line (e) again gives $\neg\neg x=r+\bigl(n-1-(r+n-1-x)\bigr)=x$. If $x=n-1$, that is, $x=1$, then $\neg x=0$ and $\neg\neg x=1\cdot0=1$ by (iii). So every tall $x$ is fixed.

There are $r+1=n-k+1$ flat elements and $k-1$ tall elements. So exactly $1+(k-1)=k$ elements are fixed, and the degree is $k/n$.
\end{proof}

\begin{corollary}\label{cor:rat}
For every rational number $q$ with $0<q\le1$ there is a finite bounded BCK-algebra whose double negation degree is $q$.
\end{corollary}

\begin{proof}
Write $q=k/n$ in lowest terms. Then $k\ge1$ and $k\le n$. If $k=1$, apply Corollary~\ref{cor:count} with $2k$ in place of $k$ and $2n$ in place of $n$: the degree is $2k/(2n)=k/n=q$. If $k\ge2$, apply it with $n$ and $k$.
\end{proof}

\begin{remark}
The Lean proof of Corollary~\ref{cor:rat} takes $n=2q_{\mathrm d}$ and $k=2q_{\mathrm n}$ in all cases, where $q_{\mathrm n}/q_{\mathrm d}$ is $q$ in lowest terms; since $q>0$, we have $q_{\mathrm n}\ge1$, so $2q_{\mathrm n}\ge2$, and $q\le1$ gives $2q_{\mathrm n}\le2q_{\mathrm d}$.
\end{remark}

\section{Formalization}
\begin{sloppypar}
Theorem~\ref{thm:main} and Theorem~\ref{thm:alg}, and the two corollaries, are formalized in Lean~4 \cite{lean} with Mathlib \cite{mathlib}. Our file is \path{Proofs/BckDouble.lean} in the repository
\end{sloppypar}
\begin{center}
\url{https://github.com/wray-lee/oeis-conjectures-lean}
\end{center}
\begin{sloppypar}\noindent
(commit \texttt{9881c07b2da9517ccfd159bb2a8801ef5f38acf4}). The file \path{Proofs/Check/BckDouble.lean} prints the axioms: only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. There is no \texttt{sorry}, \texttt{native\_decide}, or custom axiom. The main statements are as follows, with some symbols written in ASCII. The definitions \texttt{neg}, \texttt{numDN}, and \texttt{degree} are in the namespace \texttt{BoundedBCK}, with a variable \texttt{B : BoundedBCK A}.
\end{sloppypar}
{\small
\begin{verbatim}
structure BoundedBCK (A : Type*) where
  star : A -> A -> A
  zero : A
  one : A
  star_star_star : forall x y z,
    star (star (star x y) (star x z)) (star z y) = zero
  star_star_self : forall x y, star (star x (star x y)) y = zero
  star_self : forall x, star x x = zero
  zero_star : forall x, star zero x = zero
  antisymm : forall x y, star x y = zero -> star y x = zero -> x = y
  star_one : forall x, star x one = zero

def neg (x : A) : A := B.star B.one x
def numDN [Fintype A] [DecidableEq A] : Nat :=
  (Finset.univ.filter fun x => B.neg (B.neg x) = x).card
def degree [Fintype A] [DecidableEq A] : Rat := B.numDN / Fintype.card A

theorem exists_degree_eq (n k : Nat) (hk : 2 <= k) (hkn : k <= n) :
    exists B : BoundedBCK (Fin n), B.degree = (k : Rat) / n

theorem exists_degree_eq_rat (q : Rat) (h0 : 0 < q) (h1 : q <= 1) :
    exists (n : Nat) (B : BoundedBCK (Fin n)), B.degree = q
\end{verbatim}
}
\begin{sloppypar}
Here \texttt{star x y} is $x\cdot y$, and \texttt{star x y = zero} means $x\le y$; \texttt{one} is the largest element. \texttt{neg x} is $\neg x$, \texttt{numDN} is the number of elements fixed by double negation, and \texttt{degree} is the double negation degree. The algebra $A_{n,k}$ is the function \texttt{alg n k}; the flat part is $\{0,\dots,n-k\}$ and the chain above is $n-k+1<\dots<n-1$.
\end{sloppypar}

\section*{Acknowledgments}
This note and the accompanying Lean formalization are primarily AI-generated (produced with Claude, Anthropic) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed.

\end{document}